\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Separable Banach spaces with no Auerbach basis},
  pdfauthor={Maxim Cucimacra}
}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\DeclareMathOperator{\NA}{NA}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\sgn}{sgn}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}

\begin{document}

\title{Separable Banach spaces with no Auerbach basis}
\author{Maxim Cucimacra}
\thanks{\href{mailto:maxim.cucimacra@gmail.com}{\texttt{maxim.cucimacra@gmail.com}}}
\date{}

\begin{abstract}
We show that $c_0$ admits an equivalent norm for which there is no
complete Auerbach system. This answers a question of Pe\l czy\'nski in
the negative. The idea is to single out one summand in a norm of Read
type and give it sufficiently large weight. We give an explicit example
on $c_0$, for which the non-existence of an Auerbach basis has also been
verified in Lean~4. More generally, every real Banach space containing
a copy of $c_0$ and admitting a countable norming system admits a
strictly convex Read norm with the same obstruction. This applies in
particular to $C([0,1])$.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let us begin with $c_0$. Denote by $e_n$ the sequence which has a $1$
in the $n$th place and zeros everywhere else, and by $e_n^*$ the map
which reads off the $n$th entry of a sequence. Thus
\[
  e_i^*(e_j)=\delta_{ij}, \qquad
  \norm{e_i}_\infty=\norm{e_i^*}_1=1.
\]
There are two further observations one can make. Every element of $c_0$
can be approximated by finite linear combinations of the $e_i$, and
an element of $c_0$ is uniquely determined by the values the $e_i^*$
take on it.

Suppose now that we replace the supremum norm by an equivalent norm.
Which of these assertions are still true? The only thing that can go
wrong is that the norms of the vectors and the functionals may change.
One can of course normalise the vectors. The slight catch is that
having replaced $e_i$ by $a_i e_i$, we are obliged to replace $e_i^*$
by $a_i^{-1}e_i^*$, and hence the product of the two norms stays
exactly the same.

Could we get round this by starting with a different biorthogonal
system? We shall give a norm on $c_0$ for which \emph{no} choice of
vectors and functionals has all the properties in the first paragraph.

\subsection*{Auerbach bases}
Let $X$ be a real Banach space. A family $(x_i,f_i)_{i\in I}$ in
$X\times X^*$ is called \emph{biorthogonal} if $f_i(x_j)=\delta_{ij}$.
It is called \emph{complete} (or \emph{fundamental}) if the $x_i$ have
dense linear span, and \emph{total} if the $f_i$ separate points of
$X$. Equivalently, totality means that the span of the $f_i$ is
weak$^*$-dense in $X^*$. A complete, total biorthogonal system is
called a \emph{Markushevich basis}, or \emph{M-basis} for short.

A biorthogonal system for which $\norm{x_i}=\norm{f_i}=1$ for all $i$
is called an \emph{Auerbach system}. If in addition it is an M-basis,
we call it an \emph{Auerbach basis}. Thus the first paragraph says
precisely that $(e_i,e_i^*)$ is an Auerbach basis of $c_0$.

For any biorthogonal system we have
\[
  1=f_i(x_i)\leq \norm{x_i}\norm{f_i}.
\]
How close can one come to equality for \emph{all} $i$ at once?
In finite dimensions Auerbach's lemma \cite{Aue29} gives equality.

Every separable Banach space admits an M-basis by a theorem of
Markushevich \cite{Mar43}. Ovsepian and Pe\l czy\'nski \cite{OP75}
showed that one can arrange for the products to be uniformly bounded.
Pe\l czy\'nski \cite{Pel76} then showed that, given any $\varepsilon>0$,
one can arrange for
\begin{equation}\label{eq:almost}
  \norm{x_i}\norm{f_i}\leq 1+\varepsilon
  \qquad\text{for all }i.
\end{equation}
See also \cite{Tse25,Ver99} for bounds which depend on $i$.
Pe\l czy\'nski asked whether one could take $\varepsilon=0$
in \eqref{eq:almost}. In view of our observation about normalisation,
his question reads as follows \cite{Bog13,GMZ16,HMVZ08,MO245516,Tse25}.

\begin{center}
\emph{Does every separable infinite-dimensional Banach space\\
admit an Auerbach basis?}
\end{center}

The answer is \emph{no}, even if we drop the requirement of totality.

An arbitrarily small change of norm suffices to give an affirmative
answer \cite{HMVZ08}. Take an M-basis as in \eqref{eq:almost},
normalised so that $\norm{x_i}=1$, and set
\[
  q(x):=\max\bigl\{\norm{x},\ \sup_i\abs{f_i(x)}\bigr\}.
\]
Then $\norm{x}\leq q(x)\leq(1+\varepsilon)\norm{x}$, and $q(x_i)=1$.
The inequality $\abs{f_i(x)}\leq q(x)$ becomes an equality at $x_i$.
Thus $q^*(f_i)=1$ and $(x_i,f_i)$ is an Auerbach basis for $(X,q)$.

\subsection*{The main result}
Here is a first attempt at changing the norm on $c_0$. Let $r>0$ and put
\[
  p(x):=\norm{x}_\infty+r\abs{e_0^*(x)}.
\]
This does very little! We simply replace the first pair by
\[
  \left(\frac{e_0}{1+r},(1+r)e_0^*\right)
\]
and leave all the others alone. Indeed $\abs{x_0}\leq p(x)/(1+r)$,
with equality at $e_0$, and $p(e_i)=1$ for $i\geq1$.

We shall keep the idea of giving one functional a large weight.
The point is to make it impossible to deal with this functional by
altering just finitely many pairs. For this we use a norm of the form
\begin{equation}\label{eq:norm}
  p(x):=\norm{x}+\sum_{n=0}^\infty r_n\abs{v_n(x)},
  \qquad v_n\in X^*,\quad r_n>0.
\end{equation}
Norms of this type occur in the work of Read \cite{Read18},
Rmoutil \cite{Rmo17} and Kadets, L\'opez, Mart\'in and
Werner \cite{KLMW20}. The extra condition we impose on the weights is
\begin{equation}\label{eq:weight}
  r_0\norm{v_0}>1+\sum_{n=1}^\infty r_n\norm{v_n}.
\end{equation}
For a complete Auerbach system $(x_i,f_i)$, \eqref{eq:weight} forces
$v_0(x_i)=0$ for all but finitely many $i$. Our choice of the $v_n$
will force the opposite conclusion (Section~\ref{sec:obstruction}).

Denote by $\NA(X,\norm{\cdot})$ the set of functionals which attain their norm
on the closed unit ball of $X$. An equivalent norm $p$ on $X$ is
called a \emph{Read norm} if $\NA(X,p)$ contains no two-dimensional
linear subspace.

Following \cite[Definition~2.3]{KLMW20}, an \emph{operator range} in
$X^*$ is the image of an infinite-dimensional Banach space under a bounded
injective linear map into $X^*$. A subspace $Z$ of $X^*$ is called
\emph{weak$^*$-modest} if there exists a separable operator range $Y$
in $X^*$ such that
\[
  Z\cap Y=\{0\},\qquad \overline{Y}^{\,w^*}=X^*.
\]
If we can choose $Y$ to be norm-dense in $X^*$, we say that $Z$ is
\emph{modest}. Here separability always refers to the norm topology.

\begin{theorem}\label{thm:main}
Suppose that $\Span\NA(X,\norm{\cdot})$ is weak$^*$-modest in $X^*$.
Given $\varepsilon>0$, there exists a strictly convex Read norm $p$ on
$X$ such that
\[
  \norm{x}\leq p(x)\leq(2+\varepsilon)\norm{x}\qquad(x\in X)
\]
and $(X,p)$ admits no complete Auerbach system of any cardinality.
In particular $(X,p)$ has no Auerbach basis.

If $\Span\NA(X,\norm{\cdot})$ is modest, we can in addition arrange
that $(X,p)^{**}$ is strictly convex and $(X,p)^*$ is G\^ateaux smooth.
\end{theorem}

Recall that $X$ admits a \emph{countable norming system} if it embeds
isomorphically into $\ell_\infty$. For instance, if $X$ is separable
and non-zero, choose a dense sequence in its unit sphere and a norming
functional of norm one for each term of the sequence. Evaluating these
functionals gives an isometric embedding into $\ell_\infty$.

\begin{corollary}\label{cor:c0}
Every real Banach space $X$ which contains an isomorphic copy of $c_0$
and admits a countable norming system has an equivalent strictly convex
Read norm $p$ for which there is no complete Auerbach system and hence
no Auerbach basis. This applies to every separable space containing
$c_0$, in particular to $c_0$ itself and $C([0,1])$.

If $X^*$ is separable, $p$ can be chosen so that $(X,p)^{**}$ is
strictly convex and $(X,p)^*$ is G\^ateaux smooth.
\end{corollary}

If you are interested only in Pe\l czy\'nski's question, read as far as
Proposition~\ref{prop:obstruction}, then skip to
Proposition~\ref{prop:l1-operator} and Section~\ref{sec:explicit}.
This gives an elementary proof for $c_0$.

\subsection*{Some related results}
Day \cite{Day62} proved that every infinite-dimensional Banach space
has an infinite-dimensional closed subspace with an Auerbach basis.
Bogucki \cite{Bog13} gave explicit Auerbach bases for every subspace
of finite codimension in $c_0$ and for $C(K)$ when $K$ is a countable
compact metric space.

In the non-separable case Plichko \cite{Pli86} showed that
$c_0[0,1]+C[0,1]\subset\ell_\infty[0,1]$ has no Auerbach basis
in the inherited norm.
Godun \cite{God85,God90} and Godun, Lin and Troyanski \cite{GLT93}
showed that every non-separable Banach space with weak$^*$-separable
dual unit ball admits an equivalent norm with no Auerbach basis.
Assuming the Continuum Hypothesis, H\'ajek, Kania and Russo
\cite{HKR20} constructed a norm on $c_0(\omega_1)$ equivalent to
the usual one for which there is no uncountable Auerbach system.

\section{The effect of one large weight}\label{sec:obstruction}

All spaces are real and $\N=\{0,1,2,\ldots\}$. We write $B_X$ for
the closed unit ball of $X$, and $p^*$ and $p^{**}$ for the dual and
bidual norms associated to $p$.

\subsection*{What do the functionals look like?}
Suppose for the moment that the $v_n$ and the $r_n$ in \eqref{eq:norm}
are quite arbitrary, subject only to $r_n>0$ and
$\sum_n r_n\norm{v_n}<\infty$. Put
\[
  R\colon X\longrightarrow\ell_1,\qquad
  Rx:=\bigl(r_n v_n(x)\bigr)_{n\geq0}.
\]
Thus $p(x)=\norm{x}+\norm{Rx}_1$ is an equivalent norm on $X$.
In particular we can think of $(X,p)$ as the graph of $R$ in
$X\oplus_1\ell_1$. This gives us the following useful observation
(cf.~\cite{KLMW20}).

\begin{lemma}\label{lem:hb}
Suppose $p(x)=p^*(f)=f(x)=1$. Then we can write
\begin{equation}\label{eq:decomp}
  f=g+\sum_{n=0}^\infty t_n r_n v_n,
  \qquad \norm{g}=1,\quad g(x)=\norm{x},\quad \abs{t_n}\leq1.
\end{equation}
The series converges in $X^*$ and $g\in\NA(X,\norm{\cdot})$.
Moreover, whenever $v_n(x)\ne0$ we have
\begin{equation}\label{eq:sign}
  t_n=\sgn v_n(x).
\end{equation}
\end{lemma}

\begin{proof}
The functional $(z,Rz)\mapsto f(z)$ on the graph of $R$ has norm one.
By Hahn--Banach it extends to a functional of norm one on
$X\oplus_1\ell_1$. Such a functional is a pair
$(g,t)\in X^*\oplus_\infty\ell_\infty$, and hence
\[
  f(z)=g(z)+\sum_{n=0}^\infty t_n r_n v_n(z),
  \qquad \norm{g}\leq1,\quad \norm{t}_\infty\leq1.
\]
Our summability assumption gives absolute convergence in $X^*$.
Now evaluate at $x$ and subtract the two expressions for $1$. We get
\[
  0=p(x)-f(x)
    =\bigl(\norm{x}-g(x)\bigr)
     +\sum_{n=0}^\infty r_n\bigl(\abs{v_n(x)}-t_n v_n(x)\bigr).
\]
Every term on the right is non-negative. Thus $g(x)=\norm{x}$.
Since $p(x)=1$, we have $x\ne0$ and hence $\norm{x}>0$. It follows
that $g$ attains its norm one at $x/\norm{x}$. The vanishing of the
$n$th summand gives \eqref{eq:sign}.
\end{proof}

Notice that if $v_n(x)=0$ we have learnt very little about $t_n$.
In particular we cannot simply set it equal to zero.

\subsection*{How often can the first functional be non-zero?}
From now on let $T\colon\ell_1\to X^*$ be an injective contraction and set
\[
  v_n:=T(e_n),\qquad D:=\{\lambda v_n\mid n\geq1,\ \lambda>0\}.
\]
We assume that $(r_n)\in\ell_1$ with $r_n>0$, and that
\begin{equation}\label{eq:disjoint}
  T(\ell_1)\cap\Span\NA(X,\norm{\cdot})=\{0\}.
\end{equation}
The reason for introducing $T$ is that \eqref{eq:decomp} now reads
\[
  f=g+T(u),\qquad u=(r_n t_n)_{n\geq0}\in\ell_1.
\]
By \eqref{eq:disjoint}, any linear relation amongst such functionals
holds separately for the $g$'s and for the $T(u)$'s. By injectivity
it therefore holds for the $u$'s, and hence for the $t$'s, coordinate
by coordinate.

\begin{proposition}\label{prop:obstruction}
Suppose that $v_0$ belongs to the norm closure of $D$ and that
\[
  r_0\norm{v_0}>1+\sum_{n=1}^\infty r_n\norm{v_n}.
\]
Then $(X,p)$ admits no complete Auerbach system.
\end{proposition}

\begin{proof}
Suppose $(x_i,f_i)_{i\in I}$ is such a system. By Lemma~\ref{lem:hb},
\[
  f_i=g_i+T(u_i),\qquad u_i=(r_n t_{i,n})_{n\geq0},
  \qquad \norm{g_i}=1.
\]
Let us ask how many elements the set
\[
  I_0:=\{i\in I\mid v_0(x_i)\ne0\}
\]
has. It has at least one, since $v_0\ne0$ and the $x_i$ have dense span.

\smallskip
\noindent\emph{First we show that $I_0$ is finite.}
Put $C:=1+\sum_{n\geq1}r_n\norm{v_n}$. As $r_0\norm{v_0}>C$, there
exists $z\in X$ with
\begin{equation}\label{eq:test}
  r_0\abs{v_0(z)}>C\norm{z}.
\end{equation}
Here is the useful point. This is a \emph{strict} inequality, so by
density we can take $z$ to be a finite linear combination of the
$x_i$, say $z=\sum_{i\in F}a_i x_i$. If $i\in I_0$ then
$\abs{t_{i,0}}=1$ by \eqref{eq:sign}, and hence
\begin{align*}
  \abs{f_i(z)}
  &\geq r_0\abs{v_0(z)}-\abs{g_i(z)}
           -\sum_{n=1}^\infty r_n\abs{v_n(z)}\\
  &\geq r_0\abs{v_0(z)}-C\norm{z}>0.
\end{align*}
But $f_i(z)=0$ for every $i\notin F$ by biorthogonality. Thus
$I_0\subseteq F$.

\smallskip
\noindent\emph{Next we show that $I_0$ is infinite.}
Indeed, if $I_0$ is finite, then, setting $c_i:=v_0(x_i)$, we have
\[
  T(e_0)=v_0=\sum_{i\in I_0} c_i f_i.
\]
To see this, simply evaluate both sides on each $x_j$ and use
completeness. Substituting for the $f_i$ gives
\[
  T\Bigl(e_0-\sum_{i\in I_0}c_i u_i\Bigr)=\sum_{i\in I_0}c_i g_i.
\]
By \eqref{eq:disjoint} both sides vanish. Thus
$e_0=\sum_{i\in I_0}c_i u_i$. Looking at the $n$th coordinate
and dividing by $r_n$ we find that
\begin{equation}\label{eq:cancel}
  \sum_{i\in I_0}c_i t_{i,n}=0\qquad\text{for every }n\geq1.
\end{equation}

Now recall that we can approximate $v_0$ by positive multiples of
the $v_n$ with $n\geq1$. Since there are only finitely many $x_i$
to consider and $v_0(x_i)\ne0$ for each of them, we can choose
\emph{one} $n\geq1$ such that
\[
  \sgn v_n(x_i)=\sgn v_0(x_i)=\sgn c_i\qquad(i\in I_0).
\]
For this $n$, \eqref{eq:sign} and \eqref{eq:cancel} give
\[
  0=\sum_{i\in I_0}c_i\sgn c_i=\sum_{i\in I_0}\abs{c_i}>0.
  \qedhere
\]
\end{proof}

There is a useful distinction between the two parts of the proof.
We used the size of $r_0$ only in the first part. In the second part
we could make the remaining weights as small as we pleased, provided
we could still divide by them in \eqref{eq:cancel}. At no point did
we use totality or make any assumption on the cardinality of $I$.

\subsection*{Strict convexity and the Read property}
For the rest of this section suppose that $D$ is norm-dense in a
linear subspace $Y\subseteq X^*$ which contains $T(\ell_1)$ and
separates points of $X$. We retain \eqref{eq:disjoint}. In the
terminology of the introduction we will eventually take $Y$ to be
the operator range witnessing weak$^*$-modesty.

\begin{lemma}\label{lem:signs}
Let $E$ be a finite-dimensional subspace of $X$. Every linear
functional on $E$ is the restriction of an element of $Y$.
In particular, given linearly independent $x_1,\ldots,x_m$ in $X$,
we may prescribe the signs of $v_n(x_1),\ldots,v_n(x_m)$ arbitrarily
in $\{-1,1\}$ for a single $n\geq1$.
\end{lemma}

\begin{proof}
If the image of the restriction map $Y\to E^*$ were a proper subspace,
some non-zero element of $E$ would annihilate it. This contradicts
the fact that $Y$ separates points. For the second assertion take
$E$ to be the span of the $x_j$ and prescribe the values $\pm1$ on
this basis. Now approximate the resulting element of $Y$ by an element
of $D$, just as at the end of the last proof.
\end{proof}

\begin{proposition}\label{prop:geometry}
The norm $p$ is strictly convex and is a Read norm. In fact, if $h_1$
and $h_2$ are linearly independent norm-attaining functionals of
$p^*$-norm one, at least one of $h_1+h_2$ and $h_1-h_2$ fails to
attain its norm.

If $Y$ is norm-dense in $X^*$ then $p^{**}$ is strictly convex and
$p^*$ is G\^ateaux smooth.
\end{proposition}

\begin{proof}
\emph{Strict convexity.}
Suppose $p(x)=p(y)=1$ and $p(x+y)=2$. Equality must hold in each
of the triangle inequalities used in computing $p(x+y)$. In particular
\[
  \abs{v_n(x)+v_n(y)}=\abs{v_n(x)}+\abs{v_n(y)}
  \qquad(n\geq0).
\]
Thus $v_n(x)$ and $v_n(y)$ can never have strictly opposite signs.
By Lemma~\ref{lem:signs}, $x$ and $y$ are linearly dependent. Since
they have the same norm and $x+y\ne0$, we have $x=y$.

\smallskip
\noindent\emph{The Read property.}
Choose $x_1,x_2$ with $p(x_j)=h_j(x_j)=1$. On replacing
$(x_2,h_2)$ by $(-x_2,-h_2)$ if necessary we may assume that
$x_1\ne x_2$. This simply interchanges the sum and the difference.
We claim that $h_1+h_2$ cannot attain its norm.

Indeed, suppose it does. Put $a:=p^*(h_1+h_2)>0$,
$h_3:=(h_1+h_2)/a$, and choose $x_3$ with $p(x_3)=h_3(x_3)=1$.
If $t_{j,n}$ are the coefficients in Lemma~\ref{lem:hb} for the
pair $(x_j,h_j)$, the relation $h_1+h_2=a h_3$ gives
\begin{equation}\label{eq:sum}
  t_{1,n}+t_{2,n}=a t_{3,n}\qquad(n\geq0)
\end{equation}
by \eqref{eq:disjoint} and injectivity of $T$.

All we need is an $n$ such that
\[
  v_n(x_1)>0,\qquad v_n(x_2)<0,\qquad v_n(x_3)\ne0.
\]
To see that such an $n$ exists, work on $E:=\Span\{x_1,x_2,x_3\}$.
The first two inequalities define a non-empty open set in $E^*$.
Indeed, either $x_1$ and $x_2$ are independent or $x_2=-x_1$.
Since $x_3\ne0$, this open set cannot be contained in the hyperplane
of functionals vanishing on $x_3$. Apply Lemma~\ref{lem:signs} to
extend a functional satisfying all three conditions to an element of
$Y$, and approximate it by an element of $D$. Now \eqref{eq:sum}
reads $1-1=\pm a$, a contradiction. In particular no plane can be
contained in $\NA(X,p)$.

\smallskip
\noindent\emph{The bidual.}
Let us go back to the graph of $R$. The bitranspose of the isometry
$x\mapsto(x,Rx)$ is again an isometry, this time into
$X^{**}\oplus_1\ell_1^{**}$. For $\xi\in X^{**}$ and $t\in\ell_\infty$,
\[
  (R^{**}\xi)(t)
  =\xi\Bigl(\sum_{n=0}^\infty t_n r_n v_n\Bigr)
  =\sum_{n=0}^\infty t_n r_n \xi(v_n).
\]
Since $\sum_n r_n\abs{\xi(v_n)}\leq\norm{\xi}\sum_n r_n\norm{v_n}$
is finite, $R^{**}\xi$ actually lies in the canonical copy of
$\ell_1$ in $\ell_1^{**}$. Consequently
\begin{equation}\label{eq:bidual}
  p^{**}(\xi)=\norm{\xi}+\sum_{n=0}^\infty r_n\abs{\xi(v_n)}.
\end{equation}
If $Y$ is norm-dense in $X^*$, it separates points of $X^{**}$.
Thus the proof of Lemma~\ref{lem:signs} applies to $X^{**}$, and
\eqref{eq:bidual} allows us to repeat the first paragraph of this
proof verbatim. Hence $p^{**}$ is strictly convex. By duality this
implies that $p^*$ is G\^ateaux smooth.
\end{proof}

\section{Constructing the operator}\label{sec:main}

We now have to produce $T$. To see what is involved, let us go back to
$c_0$ with its usual norm. Under the identification $c_0^*=\ell_1$ we have
\begin{equation}\label{eq:c00}
  \NA(c_0,\norm{\cdot}_\infty)=c_{00},
\end{equation}
where $c_{00}$ denotes the space of finitely supported sequences.
Indeed, for $a\in\ell_1$ to attain its norm at $x\in B_{c_0}$ we must
have $\abs{x_k}=1$ whenever $a_k\ne0$. This can happen only finitely
often. Conversely, for $a$ of finite support take $x_k=\sgn a_k$ on
the support and zero elsewhere.

Thus we want to map $\ell_1$ injectively into itself in such a way
that no non-zero vector is sent to a finitely supported sequence.
At the same time we want positive multiples of the images of the
individual basis vectors $e_1,e_2,\ldots$ to be dense in $\ell_1$.
It is convenient to do this in two stages.

Write $\mathrm{even}$ and $\mathrm{odd}$ for the two embeddings of
$\ell_1$ into itself given by
\[
  \mathrm{even}(a)=(a_0,0,a_1,0,\ldots),\qquad
  \mathrm{odd}(a)=(0,a_0,0,a_1,\ldots).
\]

\begin{proposition}\label{prop:l1-operator}
There are injective linear contractions $S,U\colon\ell_1\to\ell_1$
with the following properties.
\begin{enumerate}
\item[(i)] $S(\ell_1)\cap c_{00}=\{0\}$ and
$S(\mathrm{even}(\ell_1))$ is norm-dense in $\ell_1$.
\item[(ii)] For $T_0:=S\circ U$ we have $T_0(\ell_1)\cap c_{00}=\{0\}$
and $\{\lambda T_0(e_n)\mid n\geq1,\ \lambda>0\}$ is norm-dense
in $\ell_1$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{The operator $S$.}
An element $a$ of $\ell_1$ gives us a perfectly good power series
$F_a(t):=\sum_{m\geq0}a_m t^m$ on $[-1,1]$. Let us evaluate it at
a sequence of points converging to zero. More precisely, put
\[
  s_k:=2^{-(k+1)},\qquad (Sa)_k:=s_k F_a(s_k).
\]
The extra factor $s_k$ ensures that
$\norm{Sa}_1\leq\sum_k s_k\norm{a}_1=\norm{a}_1$.

If $a\ne0$, let $m$ be the first index with $a_m\ne0$. Then
\[
  \frac{(Sa)_k}{s_k^{m+1}}
  =a_m+\sum_{j=1}^\infty a_{m+j}s_k^j
  \longrightarrow a_m,
\]
since the absolute value of the sum is at most $s_k\norm{a}_1$.
In particular \emph{all but finitely many} entries of $Sa$ are
non-zero. This proves injectivity as well as the first assertion of (i).

\smallskip
\noindent\emph{How much of $\ell_1$ do we need for density?}
We claim that even the finitely supported rational sequences with
all odd entries zero suffice. To see this, given $P\in\Q[t]$, let
$\iota P$ be the coefficient sequence of $P(t^2)$. Thus
\[
  (S(\iota P))_k=s_k P(s_k^2).
\]
Fix $j$. We want the right hand side to be $1$ at $k=j$ and small
everywhere else. Take
\[
  P_{j,N}(t):=s_j^{-1}\bigl(1-(t-s_j^2)^2\bigr)^N,\qquad N\geq1.
\]
At $k=j$ we get exactly $1$. The closest of the other points $s_k^2$
to $s_j^2$ is $s_{j+1}^2=s_j^2/4$. Thus for $k\ne j$ we have
$\eta_j\leq(s_k^2-s_j^2)^2<1$, where
$\eta_j:=(\frac34\cdot 4^{-(j+1)})^2$. Hence
\[
  \norm{S(\iota P_{j,N})-e_j}_1
  \leq\sum_{k\ne j}\frac{s_k}{s_j}(1-\eta_j)^N
  \leq 2^{j+1}(1-\eta_j)^N\xrightarrow[N\to\infty]{}0.
\]
The set $S(\iota\Q[t])$ is a rational vector space, so its closure
contains all finitely supported rational sequences. This proves (i).

\smallskip
\noindent\emph{The operator $U$.}
We could now try sending each $e_n$ to a suitably rescaled $\iota P$
and then applying $S$. This would give us density straight away.
Unfortunately we would lose injectivity. This is precisely why we
took the trouble to leave the odd coordinates free.

Enumerate $\Q[t]$ as $(P_n)_{n\geq0}$, repeating each polynomial
infinitely often, and put
\begin{equation}\label{eq:U}
  u_n:=\frac{\iota P_n}{1+\norm{\iota P_n}_1},\qquad
  U(e_n):=\frac12 u_n+2^{-(n+3)}e_{2n+1}.
\end{equation}
Since $\norm{U(e_n)}_1\leq 1/2+1/8$, the formula
$Ub=\sum_n b_n U(e_n)$ defines a contraction on $\ell_1$. Moreover
we can read off $b_n$ from the $(2n+1)$st coordinate of $Ub$, which
is simply $2^{-(n+3)}b_n$. Thus $U$ is injective.

Finally fix $P\in\Q[t]$ and let $n$ tend to infinity through the
indices for which $P_n=P$. Multiplying \eqref{eq:U} by
$\lambda:=2(1+\norm{\iota P}_1)$ and applying $S$ gives
\[
  \lambda T_0(e_n)=S(\iota P)+\lambda 2^{-(n+3)}S(e_{2n+1})
  \longrightarrow S(\iota P).
\]
By the density just proved, this gives (ii).
\end{proof}

\subsection*{Passing to an arbitrary operator range}
The operator $T_0$ makes the passage from $\ell_1$ to the general
case quite easy. We only have to find an injective map from $\ell_1$
into our operator range with dense image. Composing with $T_0$ then
takes care of the individual basis vectors.

\begin{lemma}\label{lem:range-to-l1}
Let $Y\subseteq X^*$ be a separable operator range. There exists an
injective operator $T\colon\ell_1\to X^*$ of norm one with image in
$Y$ such that $\{\lambda T(e_n)\mid n\geq1,\ \lambda>0\}$ is norm-dense
in $Y$.
\end{lemma}

\begin{proof}
Write $Y=A(E)$ with $A\colon E\to X^*$ bounded and injective.
We know that $Y$ is separable, but $E$ need not be. Choose preimages
in $E$ of a countable dense subset of $Y$, and let $E_0$ be their
closed linear span. Then $E_0$ is separable and $A(E_0)$ is dense
in $Y$. In particular $E_0$ is infinite-dimensional, since otherwise
$A(E_0)$ would be finite-dimensional and closed.

Choose an M-basis $(b_k,b_k^*)$ of $E_0$ with $\norm{b_k}=1$
\cite{Mar43}, and define
\[
  J\colon\ell_1\longrightarrow E_0,\qquad
  J(a):=\sum_{k=0}^\infty a_k b_k.
\]
Then $J$ is bounded, its image contains the span of the $b_k$, and
$b_k^*(J(a))=a_k$. Thus $AJ$ is injective with dense image in $Y$.
By Proposition~\ref{prop:l1-operator}(ii), $AJT_0$ has the required
property. Divide by its norm to finish the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Choose a separable operator range $Y$ witnessing weak$^*$-modesty of
$\Span\NA(X,\norm{\cdot})$. In the modest case take $Y$ norm-dense.
In either case $Y$ separates points of $X$. Choose $T$ as in
Lemma~\ref{lem:range-to-l1} and put $v_n=T(e_n)$. Then
\eqref{eq:disjoint} holds, and $v_0\in Y$ lies in the norm closure
of $D$.

It remains to choose the weights. Set
\begin{equation}\label{eq:weights}
  r_0:=\frac{1+\varepsilon/2}{\norm{v_0}},\qquad
  r_n:=\frac{\varepsilon}{4}\,2^{-n}\quad(n\geq1).
\end{equation}
Since $\norm{v_n}\leq1$, we have
\[
  1+\sum_{n=1}^\infty r_n\norm{v_n}
  \leq1+\frac{\varepsilon}{4}
  <1+\frac{\varepsilon}{2}=r_0\norm{v_0}.
\]
Thus Proposition~\ref{prop:obstruction} rules out a complete Auerbach
system for the norm \eqref{eq:norm}, and Proposition~\ref{prop:geometry}
gives all the stated geometric properties. Finally,
\[
  \norm{x}\leq p(x)
  \leq\bigl(2+3\varepsilon/4\bigr)\norm{x}
  \leq(2+\varepsilon)\norm{x}.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:c0}]
By \cite[Theorem~4.1]{KLMW20}, $X$ admits an equivalent norm for
which the span of the norm-attaining functionals is weak$^*$-modest.
The first assertion therefore follows from Theorem~\ref{thm:main}.

When $X$ is separable there is a direct proof which also gives
the assertion about the bidual when $X^*$ is separable. By
Sobczyk's theorem \cite{Sob41} the given copy of $c_0$ is complemented.
Thus, up to isomorphism, we may write
\[
  X=c_0\oplus_\infty Z,\qquad X^*=\ell_1\oplus_1 Z^*.
\]
If $(a,z^*)$ attains its norm on $B_{c_0}\times B_Z$, then $a$
attains its norm on $B_{c_0}$. Hence by \eqref{eq:c00},
\[
  \Span\NA(X,\norm{\cdot})\subseteq c_{00}\times Z^*.
\]

Since $Z$ is separable, $B_{Z^*}$ is weak$^*$-compact and metrisable.
Choose a weak$^*$-dense sequence $(z_k^*)$ in this ball, taking it
norm-dense if $X^*$, and hence $Z^*$, is separable
(set $z_k^*=0$ for all $k$ if $Z=\{0\}$).
Set $J(b):=\sum_k b_k z_k^*$ for $b\in\ell_1$.

Here we can use the odd coordinates a second time. Define
$\Phi\colon\ell_1\oplus_1\ell_1\to\ell_1\oplus_1 Z^*$ by
\[
  \Phi(a,b):=\bigl(S(\mathrm{even}(a)+\mathrm{odd}(b)),J(b)\bigr).
\]
This is a bounded linear map. If its first component belongs to
$c_{00}$, Proposition~\ref{prop:l1-operator}(i) and injectivity of $S$
give $\mathrm{even}(a)+\mathrm{odd}(b)=0$. Thus $a=b=0$.
In particular $\Phi$ is injective and its image $Y$ is a separable
operator range meeting $c_{00}\times Z^*$ only at zero.

To check density, first set $b=0$. By
Proposition~\ref{prop:l1-operator}(i) the norm closure of $Y$ contains
$\ell_1\times\{0\}$. Subtracting the first component of $\Phi(0,b)$
therefore gives
\[
  \ell_1\times J(\ell_1)\subseteq\overline{Y}^{\,\norm{\cdot}}.
\]
Thus $Y$ is weak$^*$-dense, and even norm-dense if $X^*$ is separable
(in which case $X$ is automatically separable).
The result follows from Theorem~\ref{thm:main}.
\end{proof}

\section{The example on \texorpdfstring{$c_0$}{c0}}\label{sec:explicit}

Let us collect the formulae one needs to write down the counterexample.
As in Proposition~\ref{prop:l1-operator}, let $s_k=2^{-(k+1)}$ and
enumerate the rational polynomials $P_n$ with infinite repetitions.
Write $A_n$ for the sum of the absolute values of the coefficients
of $P_n$. Substituting \eqref{eq:U} into the formula for $S$ gives
\begin{equation}\label{eq:explicit}
  (v_n)_k:=s_k\left(
  \frac{P_n(s_k^2)}{2(1+A_n)}+2^{-(n+3)}s_k^{2n+1}
  \right).
\end{equation}
In other words, $v_n=T_0(e_n)$.

\begin{theorem}\label{thm:explicit}
For $v_n$ as in \eqref{eq:explicit}, the formula
\[
  p(x):=\norm{x}_\infty+
         \sum_{n=0}^\infty r_n\abs{\ip{v_n}{x}}\qquad(x\in c_0)
\]
defines an equivalent strictly convex Read norm with no complete
Auerbach system for either of the following choices of weights
$(n\geq1)$.
\[
\begin{aligned}
  \textup{(i)}\quad &r_0=\frac{1+\varepsilon/2}{\norm{v_0}_1},
    &\qquad r_n&=\frac{\varepsilon}{4}\,2^{-n}\quad(\varepsilon>0),\\[5pt]
  \textup{(ii)}\quad &r_0=\frac{10}{\norm{v_0}_1},
    &\qquad r_n&=2^{-(n+1)}.
\end{aligned}
\]
In both cases $p^{**}$ is strictly convex and $p^*$ is G\^ateaux smooth.
In \textup{(i)} the norm is $(2+\varepsilon)$-equivalent to $\norm{\cdot}_\infty$.
\end{theorem}

\begin{proof}
By \eqref{eq:c00} and Proposition~\ref{prop:l1-operator}(ii),
$T_0(\ell_1)$ meets the span of the norm-attaining functionals only
at zero, and positive multiples of the $v_n$ with $n\geq1$ are
norm-dense in $\ell_1$. In case (i) we have exactly the estimates
following \eqref{eq:weights}. In case (ii) we have
\[
  1+\sum_{n=1}^\infty r_n\norm{v_n}_1\leq\frac32<10=r_0\norm{v_0}_1,
  \qquad p(x)\leq\frac{23}{2}\norm{x}_\infty.
\]
Apply Propositions~\ref{prop:obstruction} and~\ref{prop:geometry}
with $Y=T_0(\ell_1)$.
\end{proof}

\subsection*{What is formalised in Lean?}
The second choice of weights is the one used in the Lean~4
formalisation. The file \texttt{anc/AuerbachCounterexample.lean}
constructs the space \texttt{C0Read}, proves that it is a separable
infinite-dimensional real Banach space, and proves that it has no
Auerbach basis. The proof of \texttt{no\_auerbach\_basis} never uses
the totality assumption. Why does it suffice to consider sequences
here? For $i\ne j$ we have $p(x_i-x_j)\geq f_i(x_i-x_j)=1$, so by
separability any Auerbach system is countable.

There is one difference between the two proofs worth mentioning.
In Proposition~\ref{prop:obstruction} we chose a single vector $z$
in the span of the $x_i$ satisfying \eqref{eq:test}. The formal proof
first shows that $I_0$ is infinite and then chooses a subsequence
in $I_0$ along which $t_{i,n}$ converges for each $n$.
Summability of the weights gives $T_0(u_i)\to w$ in $\ell_1$ along this
subsequence. Since $\abs{t_{i,0}}=1$ throughout, we have
\[
  \norm{w}_1\geq10-\frac12=\frac{19}{2}.
\]
On the other hand $f_i$ tends to zero weak$^*$ along this subsequence.
Indeed it is eventually zero on each finite linear combination of the
$x_j$, and $p^*(f_i)=1$. Thus $g_i=f_i-T_0(u_i)$ converges weak$^*$
to $-w$. By weak$^*$ lower semicontinuity of the dual norm we obtain
\[
  \frac{19}{2}\leq\norm{w}_1=\norm{-w}_1
  \leq\liminf_i\norm{g_i}_1=1,
\]
a contradiction.

The target statement is given in
\texttt{anc/OMAStatements/S\_mo\_245516.lean}. The final declaration is
\begin{center}
\texttt{theorem OMA.disproof : $\neg$ (type\_of\% @OMA.S\_mo\_245516.main)}
\end{center}
Here \texttt{type\_of\%} refers only to the statement of the problem.
The proof uses the standard axioms \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}.
The files and instructions for independent kernel replay with
Lean~4.33.1 and Mathlib are in \texttt{anc/} (see also \cite{OMA304371}).
The general renorming theorem, the corollary and the geometric
properties of the norms are proved here on paper.

\section{Three questions}\label{sec:remarks}

\begin{remark}[{The usual norm on $C([0,1])$}]
Corollary~\ref{cor:c0} applies to $C([0,1])$. What happens if we
insist on keeping the supremum norm? Does $C([0,1])$ then have an
Auerbach basis \cite{GMZ16}? The first version of this paper left this
question open. The answer is \emph{yes}, and one can take every coordinate
functional to be a finite linear combination of point evaluations
\cite{CucInterval}. Thus whether $C([0,1])$ has an Auerbach basis depends
on the choice of equivalent norm.
\end{remark}

\begin{remark}[Reflexive spaces]
Suppose $X$ has the Radon--Nikod\'ym property. By a result of
Bandyopadhyay and Godefroy \cite[Proposition~2.23]{BG06},
$\Span\NA(X,\norm{\cdot})=X^*$ for every equivalent norm on $X$.
There is thus no room for the operator range in \eqref{eq:disjoint}.
In particular our argument says nothing about reflexive spaces.
Does every separable reflexive Banach space have an Auerbach basis?
What if we restrict ourselves to equivalent norms on $\ell_2$?
\end{remark}

\begin{remark}[How much must we change the norm?]
The $2$ in Theorem~\ref{thm:main} is easy to account for. Indeed
$p(x)\geq\norm{x}+r_0\abs{v_0(x)}$, and hence \eqref{eq:weight} gives
\[
  \sup_{\norm{x}=1}p(x)\geq 1+r_0\norm{v_0}>2.
\]
This explains the constant in \emph{our construction}. At the
beginning of the paper we saw that one can always obtain an Auerbach
basis on a separable space by an arbitrarily small change of norm.
Can one also destroy all Auerbach bases on $c_0$ by an arbitrarily
small change of norm? More precisely, given $\varepsilon>0$, is there
a norm $q$ on $c_0$ with
\[
  \norm{x}_\infty\leq q(x)\leq(1+\varepsilon)\norm{x}_\infty
  \qquad(x\in c_0)
\]
for which there is no Auerbach basis?
\end{remark}

\subsection*{Acknowledgements}
AI tools assisted in the discovery of the weighted Read norm
construction, the development of the Lean~4 formalisation and the
preparation of this manuscript. The Lean~4 kernel has checked the
disproof for the concrete example in Theorem~\ref{thm:explicit}(ii).

\end{document}